\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.15in,vmargin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage{listings}
\lstdefinestyle{lean}{
  basicstyle=\footnotesize\ttfamily, columns=fullflexible, keepspaces=true,
  breaklines=true, showstringspaces=false,
  literate={ℕ}{{$\mathbb{N}$}}1 {∃}{{$\exists$}}1 {∀}{{$\forall$}}1
    {≠}{{$\ne$}}1 {∧}{{$\wedge$}}1 {→}{{$\to$}}1 {≤}{{$\le$}}1
}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Cyclic resultants of generic reciprocal polynomials}]{hyperref}

\pdftrailerid{}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Res}{Res}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}

\title{Cyclic resultants of generic reciprocal polynomials}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 12, 2026}

\begin{document}
\maketitle

\begin{abstract}
A generic monic reciprocal polynomial of degree \(2g\) over an
algebraically closed field of characteristic zero is determined among all
monic reciprocal polynomials of that degree by its first \(g+1\) cyclic
resultants. Hillar and Levine proved generic recovery with \(2\cdot 3^g\)
cyclic resultants. The bound \(g+1\) is the prediction of Sturmfels and
Zworski in the generic formulation stated by Chidambaram and Keller. Writing \(f(X)=X^g h(X+X^{-1})\) expresses the resultants through products
of values of \(h\) at traces \(\zeta+\zeta^{-1}\) of roots of unity. We
perturb a polynomial \(h\) that vanishes at one chosen trace for each
order \(2,\ldots,g+1\). A valuation argument and a density argument give
uniqueness on a nonempty Zariski-open set of coefficients. Lean checks
the theorem using Mathlib's resultant of \(f\) and \(X^n-1\).

This work has not yet been reviewed by experts.
The proof, Lean formalization, verification code and text were produced
by AI models from OpenAI and Anthropic, working under the author's
direction.
\end{abstract}
\medskip
\noindent\textbf{Mathematics Subject Classification.} 13P15.\qquad
\textbf{Keywords.} Cyclic resultants, reciprocal polynomials, valuations.

\section{Introduction}

For a polynomial \(f\) and a positive integer \(n\), write
\(r_n(f)=\Res(f,X^n-1)\), its \(n\)th cyclic resultant. A monic
polynomial \(f\) of degree \(2g\) is reciprocal if
\(X^{2g}f(X^{-1})=f(X)\). For \(1\le j\le g\), let \(c_j(f)\) be the coefficient of \(X^j\).
These \(g\) coefficients give coordinates on the space of such polynomials.

Cyclic resultants arise in counting points over extensions of finite
fields. If \(A\) is a \(g\)-dimensional abelian variety over
\(\mathbb F_q\), then \(\#A(\mathbb F_{q^n})\) is, up to the resultant
sign convention, the \(n\)th cyclic resultant of its Frobenius
characteristic polynomial \(P_A\). This is the reversal of the
\(L\)-polynomial of \(A\), and it satisfies the \(q\)-reciprocal
identity \(P_A(X)=X^{2g}q^{-g}P_A(q/X)\). Chidambaram and Keller prove that
when \(q>Q(g)\), for their explicit threshold \(Q(g)\), the first
\(g\) point counts determine the \(L\)-polynomial and hence the zeta
function of \(A\) \cite[Theorem 1.1]{CK}. The recovery problem below
concerns monic reciprocal polynomials over an algebraically closed field
of characteristic zero.

\begin{theorem}\label{thm:main}
Let \(K\) be an algebraically closed field of characteristic zero and
\(g\ge 1\) an integer. There is a nonzero polynomial
\(D\in K[C_1,\ldots,C_g]\) such that if \(f\) is a monic reciprocal
polynomial of degree \(2g\) with \(D(c_1(f),\ldots,c_g(f))\ne0\), and
\(q\) is any monic reciprocal polynomial of degree \(2g\) with
\[
 r_n(f)=r_n(q)\qquad (1\le n\le g+1),
\]
then \(q=f\). Such polynomials \(f\) exist, since \(K\) is infinite.
\end{theorem}

Hillar and Levine proved that the first \(2\cdot 3^g\) cyclic
resultants determine a generic monic reciprocal polynomial of degree
\(2g\) \cite[Theorem 1.1]{HL}. Here generic means outside a proper
Zariski-closed set of coefficients. They record the prediction of
Bernd Sturmfels and Maciej Zworski with \(g+1\) resultants
\cite[Conjecture 1.2]{HL}. Read literally, the printed conjecture
fails for \(g\ge2\). As Abhinav Kumar pointed out on MathOverflow, a
root at \(1\) makes every cyclic resultant vanish \cite{Ku}.
There are infinitely many such polynomials in degree \(2g\), obtained
by multiplying any monic reciprocal polynomial of degree \(2g-2\)
by \((X-1)^2\).

David Speyer replied that the conjecture concerns generic roots
\cite{Sp}. Chidambaram and Keller state that \textquotedblleft the first
\(d/2+1\) cyclic resultants should determine a generic monic reciprocal
polynomial\textquotedblright{} \cite[p.~2]{CK}. Theorem~\ref{thm:main}
proves this prediction with \(d=2g\). The polynomial \(q\) in the
theorem is arbitrary, including polynomials in the exceptional set.

Fried proved that the absolute values of the full nonzero
cyclic-resultant sequence determine a real reciprocal polynomial of
even degree with positive leading coefficient \cite{Fr}.
Hillar characterized equality of nonzero cyclic-resultant sequences
and obtained recovery from the full sequence for reciprocal polynomials
and for generic monic polynomials \cite[Corollaries 1.7 and 1.12]{Hi}.
Under arithmetic hypotheses, Kedlaya showed that the first \(d\)
cyclic resultants suffice for reconstruction in a class of
degree-\(d\) zeta numerators. Kedlaya also recorded the reciprocal
prediction with the genericity condition \cite[preprint, \S9]{Ke}.

\section{Proof overview}

Call a monic reciprocal \(q\) of degree \(2g\) a rival to \(f\) if it
shares the first \(g+1\) cyclic resultants. Write the polynomials in the
variable \(Y=X+X^{-1}\). For each order \(n=2,\ldots,g+1\), the traces
\(\zeta+\zeta^{-1}\) of the primitive roots of that order form a set
\(S_n\). These sets are disjoint. When the resultants are nonzero,
matching them forces the two trace polynomials to agree at \(2\)
and to have equal squared products of their values on each \(S_n\).

We choose the least trace from each \(S_n\) in a complex embedding,
where the traces are real. The monic polynomial with those roots has
a strictly larger value at \(2\) than any polynomial formed by
choosing a different root from at least one set.

We perturb this polynomial using a small parameter \(t\) in a valued
field. A competing trace polynomial with the same value at \(2\) and
the same squared products must have a small evaluation in each set.
Interpolation shows that it reduces to a polynomial with one root
from each set. The value at \(2\) forces those roots to be the chosen
ones. Comparing the evaluations after dividing by \(t\) fixes the
signs in the squared products. A divisibility argument then proves
equality of the coefficients.

Finally, if failure of recovery were Zariski dense, there would be
a distinct competitor in a valued field with exactly this
perturbation. The resulting contradiction gives a nonempty
Zariski-open set of coefficients where recovery holds.

\section{Trace coordinates and cyclic products}

Use \(Y\) for the trace variable. Every monic reciprocal \(f\) of
degree \(2g\) has a unique expression \(f(X)=X^g h(X+X^{-1})\) with \(h\) monic of degree
\(g\). To see this, define \(T_0(Y)=2\), \(T_1(Y)=Y\), and
\(T_{j+1}(Y)=YT_j(Y)-T_{j-1}(Y)\) for \(j\ge1\). Then
\(T_j(X+X^{-1})=X^j+X^{-j}\), and \(T_j\) is monic of degree \(j\)
for \(j\ge1\). In this basis \(h\) is
\[
 h(Y)=T_g(Y)+c_g(f)+\sum_{j=1}^{g-1}c_{g-j}(f)T_j(Y).
\]
The basis change is triangular, so the coefficients of \(f\) and the
free coefficients of \(h\) are related by an affine bijection.

The trace of a root of unity \(\zeta\) is \(\zeta+\zeta^{-1}\).
Let \(I=\{2,\ldots,g+1\}\). For \(n\in I\), let \(S_n\) be the set of
distinct traces of primitive \(n\)th roots of unity in \(K\), and put
\(P_n(h)=\prod_{x\in S_n}h(x)\). For example, \(S_2=\{-2\}\) and
\(S_3=\{-1\}\) when \(3\in I\). The roots of \(Z^2-sZ+1\) for
\(s=\zeta+\zeta^{-1}\) are \(\zeta\) and \(\zeta^{-1}\), which have
the same order. Thus the sets \(S_n\) are disjoint, and \(2\), the
trace of \(1\), lies in none of them. All \(S_n\) are nonempty because
\(K\) is algebraically closed of characteristic zero. The field
generated over \(\mathbb Q\) by the roots of unity in these orders is
a finite extension and embeds in \(\mathbb C\). The images of the
traces are real and less than \(2\). Choose \(a_n\in S_n\) with least
image in \(\mathbb R\) and write \(a=(a_n)_{n\in I}\). For any choice
\(b=(b_n)_{n\in I}\) with \(b_n\in S_n\), set
\(H_b(Y)=\prod_{n\in I}(Y-b_n)\). In the embedding each factor
\(2-b_n\) is positive and at most \(2-a_n\), with strict inequality
if \(b_n\ne a_n\). Consequently, over \(K\),
\begin{equation}\label{eq:extreme}
 H_b(2)=H_a(2)\quad\Longrightarrow\quad b=a.
\end{equation}

Since \(X^n-1\) is monic, the resultant product formula and symmetry
give
\[
 r_n(f)=\Res(f,X^n-1)=(-1)^{2gn}\Res(X^n-1,f)
       =\prod_{\zeta^n=1} f(\zeta).
\]
For \(1\le d\le g+1\), define \(A_d(h)\) as the product of
\(f(\zeta)=\zeta^g h(\zeta+\zeta^{-1})\) over roots of exact order \(d\).
The orders \(1\) and \(2\) give \(A_1(h)=h(2)\) and
\(A_2(h)=(-1)^g h(-2)=(-1)^g P_2(h)\). For \(d\ge3\), group a root
\(\zeta\) with its inverse. Their powers \(\zeta^g\) and \(\zeta^{-g}\)
cancel, and their common trace contributes \(h(\zeta+\zeta^{-1})^2\).
Thus \(A_d(h)=P_d(h)^2\) for \(d\ge3\), and
\(r_n(f)=\prod_{d\mid n}A_d(h)\).

Suppose \(h(2)\prod_{n\in I}P_n(h)\ne0\) and \(q\) is a rival with
trace polynomial \(h_q\). By induction on \(d\), canceling the
nonzero factors from proper divisors of \(d\) gives
\(A_d(h_q)=A_d(h)\) for \(1\le d\le g+1\). For order two this gives
equality of \(P_2\), so their squares agree as well. We will use the
following data equalities.
\begin{equation}\label{eq:data}
 h_q(2)=h(2),\qquad P_n(h_q)^2=P_n(h)^2 \quad(n\in I).
\end{equation}

Use coordinates \(w=(w_n)_{n\in I}\) for the monic polynomials in \(Y\)
by setting
\[
 L_n(Y)=\prod_{\substack{j\in I\\j\ne n}}\frac{Y-a_j}{2-a_j},
 \qquad
 h_w(Y)=H_a(Y)+\sum_{n\in I}w_n L_n(Y).
\]
Evaluation of \(L_j\) at \(a_n\) vanishes for \(j\ne n\), and
\(L_n(a_n)\ne0\). Thus the \(L_n\) form a basis of the polynomials
of degree at most \(g-1\), and \(w\mapsto h_w\) is an affine bijection
to the monic polynomials of degree \(g\). Since \(L_n(2)=1\), and
\(a_n\) is the unique root of \(H_a\) in \(S_n\), we have
\begin{equation}\label{eq:coordinates}
 h_w(2)=H_a(2)+\sum_{n\in I}w_n,\qquad
 P_n(h_w)=w_n U_n(w),\qquad U_n(0)\ne0,
\end{equation}
where \(U_n(w)=L_n(a_n)\prod_{x\in S_n\setminus\{a_n\}}h_w(x)\).

\section{Uniqueness in a valued field}

A perturbation of \(H_a\) with every \(w_n/t\) reducing to \(1\)
has a unique trace polynomial with the data in \eqref{eq:data}.

\begin{lemma}\label{lem:local}
Let \(E\) be a field extension of \(K\), let \(\OO\subset E\) be a
valuation ring containing \(K\), and let \(\mm\) be its maximal ideal.
Suppose \(t\in\mm\) is nonzero and \(w\in E^I\) satisfies
\(w_n/t-1\in\mm\) for every \(n\). Then \(h_w(2)\) and all \(P_n(h_w)\)
are nonzero. If \(v\in E^I\) satisfies the data equalities
\eqref{eq:data} for \(h=h_w\) and \(h_q=h_v\), then \(v=w\).
\end{lemma}

\begin{proof}
Reduction modulo \(\mm\) is injective on \(K\), since every nonzero
constant is a unit of \(\OO\). Each \(w_n\) is nonzero and belongs
to \(\mm\), since \(w_n/t\) reduces to \(1\). By
\eqref{eq:coordinates}, \(h_w(2)\) reduces to \(H_a(2)\ne0\) and
\(U_n(w)\) reduces to \(U_n(0)\ne0\). Thus \(h_w(2)\) and the
\(U_n(w)\) are units, and the products \(P_n(h_w)\) are nonzero
elements of \(\mm\).

Each competing product \(P_n(h_v)\) equals \(P_n(h_w)\) up to sign,
so it is a nonzero element of \(\mm\). If no factor were in \(\mm\),
every factor would have inverse in \(\OO\). The product would then
have inverse in \(\OO\), which is impossible. For each \(n\), choose
\(b_n\in S_n\) with \(h_v(b_n)\in\mm\). The points \(b_n\) are
distinct because the sets \(S_n\) are disjoint. Lagrange interpolation
gives
\[
 h_v(Y)-H_b(Y)=
 \sum_{n\in I} h_v(b_n)\prod_{\substack{j\in I\\j\ne n}}
                  \frac{Y-b_j}{b_n-b_j},
\]
since \(h_v-H_b\) has degree at most \(g-1\). Each denominator is a
nonzero constant, so all coefficients of \(h_v-H_b\) lie in \(\mm\).
Equality of values at \(2\) gives \(H_b(2)=H_a(2)\) by reduction and
injectivity on constants. Equation~\eqref{eq:extreme} gives \(b=a\). Since \(h_v(a_n)=v_n L_n(a_n)\), every \(v_n\)
lies in \(\mm\).

For each \(n\) choose \(s_n\in\{1,-1\}\) with
\(v_n U_n(v)=s_nw_n U_n(w)\). The two \(U_n\) values reduce to the
same nonzero constant, so \(v_n/t\) is integral and reduces to \(s_n\).
Equation~\eqref{eq:coordinates} gives \(\sum_n v_n=\sum_n w_n\).
Divide by \(t\) and reduce to obtain \(\sum_n s_n=g\), since \(|I|=g\).
The residue field has characteristic zero because it contains \(K\).
It follows that every \(s_n=1\).

If \(v\ne w\), choose an index \(i\) with \(\delta=w_i-v_i\ne0\)
such that \((w_n-v_n)/\delta\in\OO\) for all \(n\). Such an index
exists because for any two nonzero differences at least one of
their two ratios belongs to \(\OO\).
The vectors \(v\) and \(w\) have the same image modulo \(\delta\OO\),
so \((U_i(w)-U_i(v))/\delta\in\OO\). Substitute
\(w_i=v_i+\delta\) into \(v_iU_i(v)=w_iU_i(w)\) and divide by
\(\delta\) to get
\[
 -U_i(w)=v_i\,\frac{U_i(w)-U_i(v)}{\delta}.
\]
Its right side lies in \(\mm\). Since \(U_i(w)\) is a unit, this
is impossible.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Call a vector \(w\in K^I\) bad if \(h_w(2)\prod_n P_n(h_w)=0\)
or if some \(v\in K^I\) distinct from \(w\) satisfies the data
equalities \eqref{eq:data} for \(h=h_w\) and \(h_q=h_v\). We show
that the bad vectors lie in a proper Zariski-closed subset.
The polynomial
\(B(w)=h_w(2)\prod_n P_n(h_w)\) is nonzero by
\eqref{eq:coordinates}. Suppose the bad vectors are Zariski dense,
that is, they meet the nonvanishing locus of every nonzero
polynomial in \(w\). The bad vectors with \(B(w)\ne0\) are also dense,
as is seen by multiplying any test polynomial by \(B\). Each such
vector has a distinct competitor satisfying the data equalities.

Consider the parameters \(t\) and \(y=(y_n)_{n\in I}\), with
\(w_n=t(1+y_n)\). Among \(K\)-valued parameters with \(t\ne0\), those
mapping to bad vectors with \(B(w)\ne0\) are dense in the full
parameter space. Indeed, given a nonzero test polynomial \(F(t,y)\),
substitute \(y_n=w_n/t-1\) and clear powers of \(t\).
The result is a nonzero polynomial \(G(t,w)\) because this change of
variables is invertible after inverting \(t\). Choose \(t_0\ne0\)
in \(K\) at which a nonzero coefficient of \(G\), viewed as a
polynomial in \(w\), stays nonzero. Density then gives a bad
\(w\) with \(B(w)G(t_0,w)\ne0\), and \(y_n=w_n/t_0-1\) gives the
desired parameters.

Now let \(A=K[t,(y_n)_{n\in I}]\) be the polynomial ring in those
parameters, and write \(w_n=t(1+y_n)\) in \(A\). Adjoin variables
\(v_n,z_n\) for \(n\in I\) and quotient by the equations
\(h_w(2)=h_v(2)\), \(P_n(h_w)^2=P_n(h_v)^2\), and
\(\sum_n z_n(v_n-w_n)=1\). Denote the resulting ring by \(R\).
Every parameter point of the dense set just constructed extends to
a \(K\)-point of \(R\), since a distinct competitor permits a solution for
the \(z_n\). Any element of the kernel of \(A\to R\) vanishes on
that dense set, so \(A\to R\) is injective. Localizing \(R\) at the
nonzero elements of \(A\) gives a nonzero ring, since none of those
elements maps to zero in \(R\). The quotient by a maximal ideal
gives a field \(E\) containing the fraction field of \(A\).
In \(E\) there is still a distinct competitor with the same data,
by the defining equations of \(R\).

The local ring \(A_{(t,(y_n)_{n\in I})}\) is contained in \(E\).
By Lemma~\ref{lem:domination} it is dominated by a valuation ring
of \(E\), so that \(t\) and all \(y_n\) lie in the maximal ideal of
that valuation ring. In \(E\) we have \(t\ne0\) and
\(w_n/t-1=y_n\). Lemma~\ref{lem:local} excludes this competitor.

The bad set is therefore contained in the zero locus of a nonzero
polynomial in \(w\). Pull it back along the affine coordinate
bijection from the \(c_j(f)\) to \(w\). This pullback is the required
nonzero polynomial \(D\). Since \(K\) is infinite, the nonvanishing locus
contains a \(K\)-point. On that locus, equality of cyclic resultants
implies the data equalities \eqref{eq:data} for \(h_w\) and \(h_v\) by the
proper-divisor cancellation above. The vector \(w\) is outside the
bad set, so \(v=w\), which gives \(q=f\). \qed

\section{Formal verification}\label{sec:verification}

The declaration below is \texttt{CyclicResultantsChallenge.recovery}.
It was checked in Lean 4.34.0 with Mathlib at revision
\href{https://github.com/leanprover-community/mathlib4/commit/5ed2965256430c3649e86755f9576b54eca72435}{\texttt{5ed29652}}.

\begin{lstlisting}[style=lean]
theorem recovery (K : Type) [Field K] [CharZero K] [IsAlgClosed K]
    (g : ℕ) (hg : 0 < g) :
    ∃ D : MvPolynomial (Fin g) K, D ≠ 0 ∧
      (∃ f : K[X], MonicReciprocal g f ∧ MvPolynomial.eval (freeCoefficients g f) D ≠ 0) ∧
      ∀ f q : K[X], MonicReciprocal g f → MonicReciprocal g q →
        MvPolynomial.eval (freeCoefficients g f) D ≠ 0 →
        (∀ n : ℕ, 1 ≤ n → n ≤ g + 1 → cyclicResultant f n = cyclicResultant q n) →
        f = q
\end{lstlisting}

The predicate \texttt{MonicReciprocal} requires monicity, degree
\(2g\), and symmetry of the coefficients at indices \(j\) and \(2g-j\)
for \(0\le j\le 2g\). The symmetry is equivalent to
\(X^{2g}f(X^{-1})=f(X)\). The function \texttt{freeCoefficients}
indexes the coefficient of \(X^{i+1}\) by \(i:\texttt{Fin g}\).
The statement gives a nonzero \(D\), a polynomial where \(D\)
evaluates to a nonzero value, and uniqueness for every such polynomial
against any monic reciprocal rival of the same degree.
The function \texttt{cyclicResultant} uses Mathlib's
\texttt{Polynomial.resultant} on \(f\) and \(X^n-1\).
This is the Sylvester determinant at degrees \(2g\) and \(n\).
The monicity of \(X^n-1\) and the sign \((-1)^{2gn}=1\) give exactly
the product formula in Section~3. In the density argument of
Section~5, Lean uses an ultrafilter on the parameters with competitors
in place of localization.

Lean reports \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. \href{https://github.com/ammkrn/nanoda_lib}{Nanoda},
an independent Lean type checker from the Lean 4.35.0 toolchain,
replayed 55,490 declarations from the export of \texttt{SZ.recovery}. To test
rejection of an invalid proof, the checker replaced the theorem's
proof term with the proposition it asserts. Nanoda rejected the
modified export. The
\href{https://github.com/6/clank-lab/tree/sturmfels-zworski-cyclic-resultants-v1/results/sturmfels-zworski-cyclic-resultants}{accompanying
Lean source and checks} give reproduction instructions.

\begin{appendices}
\section{Valuation rings dominating a local domain}

\begin{lemma}\label{lem:domination}
Let \(A_0\) be a local domain contained in a field \(E\). There is
a valuation ring \(\OO\) of \(E\) dominating \(A_0\), meaning that it
contains \(A_0\) and its maximal ideal contracts to that of \(A_0\).
\end{lemma}

\begin{proof}
Order the local subrings of \(E\) dominating \(A_0\) by domination.
A chain has an upper bound given by its union, whose maximal ideal
is the union of the chain's maximal ideals. By Zorn's lemma take
a maximal such ring \(V\) with maximal ideal \(\mathfrak n\).
For \(x\in E^\times\), if \(\mathfrak n V[x]\) is proper, localize
\(V[x]\) at a maximal ideal containing it. The resulting ring dominates
\(V\), so \(x\in V\). Otherwise write \(1=\sum_{j=0}^m b_j x^j\)
with \(b_j\in\mathfrak n\) and \(m\ge1\). Multiplication by \(x^{-m}\)
gives an equation for \(x^{-1}\) with leading coefficient \(1-b_0\),
a unit. Thus \(V[x^{-1}]\) is a finite \(V\)-module, and
\(\mathfrak n V[x^{-1}]\) is proper by Nakayama's lemma. Localizing
as before gives \(x^{-1}\in V\). This proves the valuation ring
property for \(V\).
\end{proof}

\section{Small degrees}

Explicit formulas illustrate recovery in the two smallest degrees.
For \(g=1\), \(f=X^2+bX+1\) has \(r_1(f)=2+b\), which recovers \(b\).
For \(g=2\), write \(h(Y)=Y^2+bY+c\). Then
\(r_1(f)=4+2b+c\) and \(r_2(f)=r_1(f)(4-2b+c)\). When \(r_1(f)\ne0\),
these determine \(b=(r_1(f)-r_2(f)/r_1(f))/4\) and
\(c=r_1(f)-4-2b\). Thus \(g=1\) and \(g=2\) each require fewer than \(g+1\) resultants
for generic recovery. The theorem gives a sufficient number uniformly
in \(g\).

\end{appendices}

\end{document}